\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  % disable illegal ligatures
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={A closed universe with a tension: what a flat four-space base excludes in cosmology, and where the data stand in November 2026},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{A closed universe with a tension: what a flat four-space base
excludes in cosmology, and where the data stand in November 2026}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{November 2026}

\begin{document}
\maketitle
\begin{abstract}
In a picture where space is flat Euclidean four-space and the universe's
matter occupies one advancing round three-sphere, cosmology is not
fitted but restricted. The restrictions are:

\begin{itemize}
\tightlist
\item
  spatial sections are closed;
\item
  the vacuum term is a tension with \(w = -1\) exactly, since it has no
  degree of freedom;
\item
  the curvature perturbation is the sphere's radial lift, so the
  \(\delta N\) formalism is native;
\item
  there are no inflationary tensor modes at observable scales, since the
  metric is induced and its tensor composite lies above the one-graviton
  level, so \(r \approx 0\);
\item
  the base's own fields are parity-even, and its positive Euclidean
  measure forbids an elementary axion coupling to photons, so the
  isotropic birefringence angle is \(\beta = 0\).
\end{itemize}

The observed vacuum density is \(1/(\Lambda\ell)^2\) of the tension,
with \(\ell\) the de Sitter radius. That is an identity, and what sets
\(\ell\) is open. The base does not replace the Standard Model or
quantum field theory. Fields it does not produce itself (the inflaton,
any quintessence) are taken over from standard physics, and each must
then be placed in the embedding picture, as the inflaton is.

We set each restriction against current data:

\begin{itemize}
\tightlist
\item
  \textbf{Curvature.} DESI DR2 BAO with the CMB gives
  \(\Omega_k = 0.0023 \pm 0.0011\), which puts flatness 2.1\(\sigma\)
  from the central value, on the open side. A refit of the closed window
  puts its best fit at the flat edge, with the leaf's radius at least
  \(1.7\times10^{62}\) Planck lengths.
\item
  \textbf{Evolving dark energy.} The preference stands at 2--3\(\sigma\)
  in most combinations (up to 4.2\(\sigma\) in one). The tension's
  \(w = -1\) is fixed. If the preference is confirmed, it is a field
  taken over from standard physics, rolling on top of the tension.
\item
  \textbf{Tensors.} \(r < 0.034\) is consistent with \(r \approx 0\);
  LiteBIRD will decide against \(r = 12/N^2\).
\item
  \textbf{Birefringence.} A joint ACT--Planck analysis reports
  \(\beta = 0.277° \pm 0.057°\). If that is confirmed it requires a
  pseudoscalar coupled to photons through a chiral fermion sector's
  anomaly, the only coupling the base allows.
\end{itemize}

Nothing in current data is significant against the base. Its sharpest
tests are a confirmed open universe and a primordial \(B\)-mode at
Starobinsky's level.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.24322835}{10.5281/zenodo.24322835},
with its verification scripts (tests 322 and 613) and run log. Appendix
V indexes every displayed result against the check that verifies it and
discloses the use of AI systems. The author's other work is archived at
concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

\textbf{What is known.} Flat \(\Lambda\)CDM fits the CMB, baryon
acoustic oscillations and supernovae, with open questions about the sign
of the curvature (Di Valentino, Melchiorri and Silk 2020; Handley 2021)
and, since DESI, about whether dark energy evolves (DESI Collaboration
2025). The \(\delta N\) formalism computes the curvature perturbation as
the perturbation of the number of e-folds between uniform-density slices
(Starobinsky 1985; Sasaki and Stewart 1996; Lyth, Malik and Sasaki
2005). Starobinsky's \(R^2\) inflation predicts \(r = 12/N^2\)
(Starobinsky 1980). A single minimally coupled scalar cannot cross to
\(w < -1\) (Vikman 2005). Isotropic birefringence would signal a
parity-violating pseudoscalar (Minami and Komatsu 2020).

\textbf{What is new.} The base is that of {[}W1{]} and {[}W4{]}: flat
\(E^4\), a matter leaf advancing as a round \(S^3\), one corrugation
field, one wall, with Lorentzian physics only through reconstruction. In
it:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
the base
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
spatial curvature & closed, \(\Omega_k < 0\) & derived (the leaf is a
closed round \(S^3\)) \\
vacuum term & tension, \(w = -1\) exactly & derived (no degree of
freedom) \\
curvature perturbation & the leaf's lift \(=\mathcal R = \delta N\) &
derived (Section 4) \\
primordial tensors & \(r \approx 0\) & derived (Section 5) \\
isotropic birefringence & \(\beta = 0\); an elementary axion coupling is
forbidden & derived (Proposition 5.2) \\
vacuum density & \(\rho_\Lambda/\sigma = 1/(\Lambda\ell)^2\) & identity;
\(\ell\) open (Section 6) \\
the scalar spectrum's source & an inflaton & taken over from standard
physics; on the stack it sees a depth-2 well on the reflection leaf
(Section 4) \\
an evolving total \(w\) & a scalar on top of the tension & hosted if
present, taken over from standard physics as the inflaton is \\
a nonzero \(\beta\) & a pseudoscalar coupled through a chiral fermion
sector's anomaly & the only coupling allowed (Proposition 5.2) \\
\end{longtable}

Section 7 sets each derived line against the data.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{premises}{%
\subsection{2. Premises}\label{premises}}

From {[}W1{]} and {[}W4{]}: the leaf as a round \(S^3\) of radius \(a\)
in flat \(E^4\), advancing radially with \(\ln a\) as the advance; the
tension \(\sigma = 9/4\) and \(G = 6\pi/\Lambda^2\) in Planck units
{[}W1{]}; the reconstruction of Lorentzian physics from the Euclidean
measure {[}W4{]}. The field equations are those of the induced
Einstein--Hilbert action. On the concentric stack the reconstruction
returns closed Friedmann--Robertson--Walker, and the leaf obeys the
closed Friedmann equations, \(H^2 + 1/a^2 = 8\pi G\rho/3\) and
\(\ddot a/a = -\tfrac{4\pi G}3(\rho + 3p)\). The only radiating part of
the field equations is the transverse-traceless stretch of the
corrugations, \(G^{TT} = \tfrac12(k^2 - \omega^2)h\), sourced by
\(8\pi G\,T^{TT}\); the lift, the leaf's scalar shape and its shift are
constrained and carry nothing away.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-tension}{%
\subsection{3. The tension}\label{the-tension}}

\textbf{Proposition 3.1.} \emph{The Euclidean swept tension
\(S_E = \sigma\int\sqrt{g_3}\,d^3x\,d\tau\), with the proper time
\(d\tau = N\,dt\) varied with the metric before the synchronous gauge
\(N = 1\) is imposed, continues, with \(\tau = it\), to \(-S_E = iS_L\)
with \(S_L = -\sigma\int\sqrt{-g}\,d^4x\), so
\(T_{ab} = -\sigma g_{ab}\): \(p = -\rho\) and \(w = -1\) for every
metric, invariant under every boost.} \emph{(test 613 P1)}

\(w = -1\) is not a fitted value. The tension has no dynamical variable
that could make it evolve, so with no field beyond the base the dark
energy is the tension, and \(w = -1\) is the prediction. The base
carries fields taken over from standard physics, as standard physics
does. \textbf{A confirmed evolving total \(w\) would not falsify it: it
would be a scalar rolling on top of the tension, and the data would be
telling us that such a field exists.} The constraint on that field is
the standard one: a single minimally coupled scalar cannot carry the
total to \(w < -1\) (Vikman 2005), which is the direction DESI's
\(w_0w_a\) fits cross into at early times.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-lift-is-the-curvature-perturbation-and-it-is-delta-n}{%
\subsection{\texorpdfstring{4. The lift is the curvature perturbation,
and it is
\(\delta N\)}{4. The lift is the curvature perturbation, and it is \textbackslash delta N}}\label{the-lift-is-the-curvature-perturbation-and-it-is-delta-n}}

\textbf{Proposition 4.1.} \emph{The radial graph
\(r = ae^{\varepsilon\zeta}\) over the leaf has induced metric
\(a^2e^{2\varepsilon\zeta}(\gamma + \varepsilon^2d\zeta^2)\) and scalar
curvature}
\[R = \frac6{a^2} - \frac4{a^2}(\Delta + 3)\,\varepsilon\zeta + O(\varepsilon^2). \tag{4.1}\]
\emph{This is the closed-slice relation
\(\delta^{(3)}R = -(4/a^2)(\nabla^2 + 3K)\mathcal R\), with the lift as
the comoving curvature perturbation.} \emph{(P2)}

The leaf is the matter's proper-time slice, hence comoving, so the lift
is \(\mathcal R\). On superhorizon scales, for adiabatic perturbations,
\(\mathcal R\) equals the curvature perturbation \(\zeta\) on
uniform-density slices, and it is conserved: patches with the same
history differ only by an offset in the advance, and an offset stays an
offset. And since the lift is \(\delta\ln a\), with \(\ln a\) the
advance, it is the perturbation of the number of e-folds: \(\delta N\),
with the separate-universe picture native, leaf by leaf.

The scalar spectrum itself is not the base's. The corrugation's own
spectrum is blue, \(n_s = 3\), and the \(\Delta^2\) piece's is flat. A
red tilt needs a non-conformal field, an inflaton taken over from
standard physics. On the stack it is the field minimally coupled with de
Sitter's weight, which there is the corrugation's operator plus a
reflectionless Pöschl--Teller well of depth 2 on the reflection leaf,
the throat of de Sitter's stack. A mass lowers the well to depth
\(2 - m^2\ell^2\) and keeps it even about the reflection leaf, so the
inflaton is reflection positive through it {[}W4{]}. Where its
fluctuation delays the end of inflation the leaf advances further, so it
writes \(\mathcal R = -H\delta\phi/\dot\phi\) onto the leaf as a lift.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{tensors-and-parity}{%
\subsection{5. Tensors and parity}\label{tensors-and-parity}}

\textbf{Proposition 5.1 (no inflationary tensors).} \emph{In the base
the metric is induced, and its tensor part is a composite of two
corrugations. On \(S^3 = SU(2)\) a corrugation of degree \(\ell\)
carries the representation \((\tfrac\ell2, \tfrac\ell2)\) of
\(SU(2)\times SU(2)\), and a transverse-traceless tensor at level \(L\)
carries
\((\tfrac L2 + 1, \tfrac L2 - 1)\oplus(\tfrac L2 - 1, \tfrac L2 + 1)\),
with one-graviton frequency \(\sqrt{L(L + 2)}\). A product of two
corrugations contains spins only up to \(\tfrac12(\ell_1 + \ell_2)\) on
each side, so it reaches tensor level \(L\) only if
\(\ell_1 + \ell_2 \ge L + 2\). On the stack a corrugation has frequency
\(n = \ell + 1\), so the composite starts at \(n_1 + n_2 \ge L + 4\),
above the one-graviton level for every \(L\):
\((L + 4)^2 - L(L + 2) = 6L + 16 > 0\).} \emph{(P3, P8)}

The composite is a derivative bilinear such as
\(\nabla_af_1\,\nabla_bf_2\), not \(f_1f_2\), and the selection rule
still holds. In the left-invariant frame of \(SU(2)\), the frame
derivatives and the basis tensors \(\theta^a\odot\theta^b\) are
invariant under the left factor, so derivatives can raise the right spin
by two but leave the left spin at most \(\tfrac12(\ell_1 + \ell_2)\);
that rules out \((\tfrac L2 + 1, \tfrac L2 - 1)\) unless
\(\ell_1 + \ell_2 \ge L + 2\). The right-invariant frame does the same
for the other summand. At \(\ell_1 = \ell_2 = 1\), for example, Obata's
identity gives
\(dx_0\odot dx_1 = \tfrac12\mathcal L_{x_0\nabla x_1}\gamma + x_0x_1\gamma\),
with no transverse-traceless part.

So the tensor two-point function is a two-corrugon spectrum from
frequency \(L + 4\) up, with no one-particle pole at the graviton's
frequency. Classically the tensor field is the corrugations' stretch,
the retarded response of \(G^{TT} = \tfrac12(k^2 - \omega^2)h\) to the
transverse-traceless stress (Section 2). Conformal fields are not
amplified by expansion, so the composite never freezes out, and it is
negligible at CMB scales. An inflaton's transverse-traceless stress,
\((\partial_i\delta\phi\,\partial_j\delta\phi)^{TT}\), is second order
in its fluctuation, so the only primordial tensors are those sourced at
second order by the scalar perturbations. Hence \(r \approx 0\),
whatever the inflaton. Starobinsky's \(r = 12/N^2\) is \(0.0048\),
\(0.0040\) and \(0.0033\) at \(N = 50, 55, 60\) (P7). A confirmed
primordial \(B\)-mode at that level would falsify the base.

\textbf{Parity.} The base's own fields are parity-even. The corrugation
is a scalar, the leaf's normal displacement, and it enters the left- and
right-handed curvatures equally, so it produces no gravitational-wave
chirality.

\textbf{Proposition 5.2 (no elementary axion).} \emph{A real bosonic
pseudoscalar \(a\) coupled to photons enters the Euclidean action as}
\[S_{E,\rm int} = \frac{i}{4}\,g_{a\gamma\gamma}\int a\,\epsilon_{\mu\nu\rho\sigma}F_{\mu\nu}F_{\rho\sigma}\,d^4x ,\]
\emph{a phase. The base's measure on \(E^4\) is real and positive, so an
elementary coupling of this kind is excluded, and the base gives
\(\beta = 0\). A pseudoscalar whose coupling to \(F\tilde F\) is
generated by a chiral fermion sector's anomaly is allowed.} \emph{(P9)}

\emph{Proof.} Let \(\theta\) be the reflection
\((\mathbf x, x_4) \mapsto (\mathbf x, -x_4)\) about the leaf. A real
bosonic field is even under it, \((\Theta a)(x) = a(\theta x)\): with a
minus sign, for real \(f \geq 0\) supported at \(x_4 > 0\) the
observable \(F = \int fa\) would have
\(\langle\Theta F, F\rangle = -\iint f(x)f(y)\,G(x - \theta y) < 0\),
since the free propagator \(G = 1/4\pi^2|x - y|^2\) is positive, and
reflection positivity would fail. The pullback of the field strength by
\(\theta\) flips the components with one index along \(x_4\) and keeps
the rest, so \(\epsilon_{\mu\nu\rho\sigma}F_{\mu\nu}F_{\rho\sigma}\)
changes sign: the density is odd. A reflection-invariant action, which
reconstruction needs, therefore carries the coupling with a factor
\(i\), which is what the Wick rotation of the Lorentzian
\(\tfrac14 g_{a\gamma\gamma}aF\tilde F\) gives (\(dt = -i\,d\tau\),
\(\mathbf E_L = i\mathbf E_E\)). A real positive measure carries no
phase. The QCD vacuum angle is excluded the same way. The QCD sector is
vector-like, and its measure on \(E^4\), the quark determinant included,
is real and positive in every winding sector only at \(\bar\theta = 0\),
Vafa and Witten's premise (Vafa and Witten 1984). So positivity fixes
the physical angle, \(\bar\theta = \theta - \arg\det(M_uM_d) = 0\): a
chiral rotation moves phase between \(\theta\) and the quark masses and
leaves \(\bar\theta\) unchanged, and it is \(\bar\theta\) that the
positive measure sets. Reflection positivity alone would not do it,
since a boundary term along the advance is a phase on each leaf's states
and cancels in \(\langle\Theta F, F\rangle\); it is the positivity of
the measure itself. The weak phase lives in the chiral sector, so CP
violation in the weak interactions survives. A chiral fermion sector's
determinant carries a phase already, and a pseudoscalar's coupling to
\(F\tilde F\) that arises from it on bosonisation (Fujikawa 1979; Wess
and Zumino 1971), as in \(\pi^0 \to \gamma\gamma\), is that phase.
\(\square\)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-cosmological-term}{%
\subsection{6. The cosmological term}\label{the-cosmological-term}}

\textbf{Proposition 6.1.} \emph{In Planck units, \(G = 1\): (a) on the
round leaf the tension rung and the energy rung differ by
\(\sigma W_0/(W_2/4\pi G) = (\Lambda a)^2/2 = 3\pi a^2\). (b) If the
observed vacuum density is that of a de Sitter radius \(\ell\),
\(\rho_\Lambda = 3/8\pi\ell^2\), then
\(\rho_\Lambda/\sigma = 1/(\Lambda\ell)^2\) identically. Today
\(\sigma/\rho_\Lambda = 1.9\times10^{123}\), with
\(\Lambda\ell = 4.4\times10^{61}\).} \emph{(P4, P5)}

Part (b) is the familiar holographic form,
\(\rho_\Lambda \sim 1/(G\ell^2)\) (Cohen, Kaplan and Nelson 1999), with
its coefficient fixed: the tension is \(\sigma = 9/4\), and
\(\Lambda^2 = 8\pi G\sigma/3\). It is an identity, not an explanation.
What sets \(\ell\), and why the Planck-scale tension does not gravitate
today at its full size, are open, as they are in standard physics.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{where-the-data-stand-2-november-2026}{%
\subsection{7. Where the data stand (2 November
2026)}\label{where-the-data-stand-2-november-2026}}

\textbf{Curvature.} The base requires \(\Omega_k < 0\).

\begin{itemize}
\tightlist
\item
  DESI DR2 BAO with the CMB gives \(\Omega_k = 0.0023 \pm 0.0011\) (DESI
  Collaboration 2025). With the DR2 Lyman-\(\alpha\) full-shape data,
  \(10^3\Omega_k = 2.1 \pm 1.1\) (DESI Collaboration 2026). Planck
  2018's temperature and polarization with CMB lensing, without BAO,
  gave \(\Omega_k = -0.0106 \pm 0.0065\) (Planck Collaboration 2020).
\item
  A profile-likelihood refit of the closed window (\(w = -1\),
  \(-0.0045 < \Omega_k < 0\)) to DESI DR2 BAO, Planck 2018's distance
  priors and three supernova samples puts its best fit at the flat edge
  in every combination. With the free-curvature distance priors,
  \(\Delta\chi^2 = 4\) is reached at \(|\Omega_k| = 0.0023\), so the
  leaf's radius today is at least \(1.7\times10^{62}\) Planck lengths
  (\(2.4\times10^{62}\) with the flat-model priors), and the ladder
  ratio of Proposition 6.1(a) is at least \(2.9\times10^{125}\) (the
  refit, \texttt{test\_322}, this paper's bundle; P6).
\item
  A Gaussian approximation to DESI's published value gives the same
  picture with a tighter edge: flatness is 2.1\(\sigma\) from the
  central value, on the open side, and \(\Delta\chi^2 = 4\) above the
  flat edge is reached at \(|\Omega_k| = 0.00088\), a radius above
  \(2.8\times10^{62}\) Planck lengths and a ladder ratio above
  \(7\times10^{125}\) (P6).
\item
  \textbf{This is the base's sharpest test.} A confirmed open universe
  would falsify it.
\end{itemize}

\textbf{Dark energy.} The tension's \(w = -1\) is fixed, and with no
field beyond the base it is the prediction.

\begin{itemize}
\tightlist
\item
  DESI DR2 with the CMB prefers \(w_0 > -1\), \(w_a < 0\) at
  3.1\(\sigma\), and at 2.8\(\sigma\), 3.8\(\sigma\) and 4.2\(\sigma\)
  with Pantheon+, Union3 and DES-SN5YR (DESI Collaboration 2025). DES
  Year 6 with DESI BAO gives 2.3\(\sigma\), and 3.0\(\sigma\) with the
  CMB (DES Collaboration 2026). DESI's DR2 Lyman-\(\alpha\) analysis
  prefers \(w_0w_a\) at 2.7\(\sigma\) with the CMB, and at 3.2\(\sigma\)
  with supernovae as well (DESI Collaboration 2026).
\item
  The refit finds that the closed window absorbs none of the preference:
  its best fit sits at the flat edge in every combination. If the
  preference is confirmed, it is a field taken over from standard
  physics, on top of the tension, as it would be on \(\Lambda\)CDM, and
  closure cannot stand in for it.
\end{itemize}

\textbf{Tensors.} The base predicts \(r \approx 0\).

\begin{itemize}
\tightlist
\item
  The bound is \(r < 0.036\) (BICEP/Keck 2021), and \(r < 0.034\) in a
  combined 2025 analysis (Balkenhol et al.~2025).
\item
  LiteBIRD targets \(\delta r \sim 10^{-3}\) (LiteBIRD Collaboration
  2023), enough to separate \(r \approx 0\) from \(r = 12/N^2\).
\end{itemize}

\textbf{Birefringence.} The base's own fields give \(\beta = 0\).

\begin{itemize}
\tightlist
\item
  ACT DR6 gives \(\beta = 0.215° \pm 0.074°\) (2.9\(\sigma\);
  Diego-Palazuelos and Komatsu 2025). A joint ACT--Planck analysis gives
  \(0.277° \pm 0.057°\) (4.8\(\sigma\)), taking the instrumental priors
  at face value, and states that unresolved systematics must be
  understood first (Eskilt 2026).
\item
  If confirmed, \(\beta\) requires a pseudoscalar coupled to photons
  through a chiral fermion sector's anomaly (Proposition 5.2), the only
  coupling the base allows.
\end{itemize}

\textbf{The Hubble constant.} In the refit the window's \(H_0\) is flat
\(\Lambda\)CDM's, 68.5--69.0 km s\(^{-1}\) Mpc\(^{-1}\), so the base
neither eases nor worsens the Hubble tension.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{summary}{%
\subsection{8. Summary}\label{summary}}

A flat four-space base with one advancing round leaf restricts cosmology
to a closed universe with an exact \(w = -1\) tension, a curvature
perturbation equal to the leaf's lift and native to \(\delta N\), no
inflationary tensors and no parity violation of its own. The observed
vacuum density is \(1/(\Lambda\ell)^2\) of the tension, an identity with
\(\ell\) open. Nothing in current data is significant against the base:
curvature leans open at 2.1\(\sigma\), the evolving-\(w\) preference
stands at 2--4\(\sigma\) and would, if confirmed, be a field on top of
the tension, \(r\) is consistent, and a confirmed birefringence would
need a pseudoscalar coupled through a chiral fermion sector's anomaly,
since the base forbids an elementary axion coupling. The sharpest tests
are a confirmed open universe and a primordial \(B\)-mode at
Starobinsky's level.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} \texttt{test\_613\_closed\_leaf\_cosmology.py} (Python
3, sympy, numpy), 9 checks, all pass. The bundle also holds
\texttt{test\_322\_ks\_cosmology\_refit.py} (6 checks), which the table
cites, all passing. Its docstring registers each check before the run.
It types in published values and fits no data. The run log is
\texttt{RUN\_LOG.txt}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Proposition 3.1 & P1 \\
Proposition 4.1 & P2 (symbolic Ricci scalar of the radial graph) \\
Proposition 5.1 & P3, P8 (the selection rule) \\
Proposition 5.2 & P9 (the reflection parity of \(\epsilon FF\), the
positive kernel, the phase) \\
Proposition 6.1 & P4, P5 \\
§7 curvature numbers & P6 (the refit's radius and ratio; the Gaussian
approximation to the published value) \\
§5, §7 Starobinsky's \(r\) & P7 \\
the refit's fits & \texttt{test\_322} (this paper's bundle) \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude)
were used, under the author's direction, to derive and check results,
search the literature, draft the paper and write and run the
verification scripts. Independent reviews by ChatGPT (OpenAI) and Gemini
(Google) were checked against the scripts, and the points that held were
applied. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  L. Balkenhol et al., \emph{Inflation at the end of 2025: constraints
  on \(r\) and \(n_s\) using the latest CMB and BAO data},
  arXiv:2512.10613 (2025).
\item
  BICEP/Keck Collaboration, \emph{Improved constraints on primordial
  gravitational waves using Planck, WMAP, and BICEP/Keck observations
  through the 2018 observing season}, Phys. Rev.~Lett. 127 (2021)
  151301, arXiv:2110.00483.
\item
  A. G. Cohen, D. B. Kaplan and A. E. Nelson, \emph{Effective field
  theory, black holes, and the cosmological constant}, Phys. Rev.~Lett.
  82 (1999) 4971--4974.
\item
  DES Collaboration, \emph{Constraints on dynamical dark energy from
  multiple probes in the full Dark Energy Survey}, arXiv:2605.27221
  (2026).
\item
  DESI Collaboration, \emph{DESI DR2 Results II: Measurements of baryon
  acoustic oscillations and cosmological constraints}, arXiv:2503.14738
  (2025).
\item
  DESI Collaboration, \emph{DESI DR2 Results IV: Alcock--Paczyński
  measurements from the Lyman alpha forest and cosmological
  constraints}, arXiv:2607.27410 (2026).
\item
  E. Di Valentino, A. Melchiorri and J. Silk, \emph{Planck evidence for
  a closed Universe and a possible crisis for cosmology}, Nature Astron.
  4 (2020) 196--203.
\item
  P. Diego-Palazuelos and E. Komatsu, \emph{Cosmic birefringence from
  the Atacama Cosmology Telescope Data Release 6}, arXiv:2509.13654
  (2025).
\item
  J. R. Eskilt, \emph{Cosmic birefringence from a joint analysis of ACT
  and Planck}, arXiv:2608.06480 (2026).
\item
  K. Fujikawa, \emph{Path-integral measure for gauge-invariant fermion
  theories}, Phys. Rev.~Lett. 42 (1979) 1195--1198.
\item
  W. Handley, \emph{Curvature tension: evidence for a closed universe},
  Phys. Rev.~D 103 (2021) L041301.
\item
  LiteBIRD Collaboration, \emph{Probing cosmic inflation with the
  LiteBIRD cosmic microwave background polarization survey}, Prog.
  Theor. Exp. Phys. 2023 (2023) 042F01, arXiv:2202.02773.
\item
  D. H. Lyth, K. A. Malik and M. Sasaki, \emph{A general proof of the
  conservation of the curvature perturbation}, JCAP 05 (2005) 004.
\item
  Y. Minami and E. Komatsu, \emph{New extraction of the cosmic
  birefringence from the Planck 2018 polarization data}, Phys.
  Rev.~Lett. 125 (2020) 221301.
\item
  Planck Collaboration, \emph{Planck 2018 results. VI. Cosmological
  parameters}, Astron. Astrophys. 641 (2020) A6.
\item
  M. Sasaki and E. D. Stewart, \emph{A general analytic formula for the
  spectral index of the density perturbations produced during
  inflation}, Prog. Theor. Phys. 95 (1996) 71--78.
\item
  A. A. Starobinsky, \emph{A new type of isotropic cosmological models
  without singularity}, Phys. Lett. B 91 (1980) 99--102.
\item
  A. A. Starobinsky, \emph{Multicomponent de Sitter (inflationary)
  stages and the generation of perturbations}, JETP Lett. 42 (1985)
  152--155.
\item
  C. Vafa and E. Witten, \emph{Parity conservation in quantum
  chromodynamics}, Phys. Rev.~Lett. 53 (1984) 535--536.
\item
  A. Vikman, \emph{Can dark energy evolve to the phantom?}, Phys. Rev.~D
  71 (2005) 023515.
\item
  J. Wess and B. Zumino, \emph{Consequences of anomalous Ward
  identities}, Phys. Lett. B 37 (1971) 95--97.
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}